\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,array,tikz}
\definecolor{deep}{HTML}{103947}
\definecolor{sea}{HTML}{006760}
\definecolor{rust}{HTML}{A84428}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Enyan Li},
 pdftitle={Sardines on a Lattice I - Rule Classes and the Dynamics of Rule 3240}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\w}[1]{\mathtt{#1}}
\newcommand{\ph}{\varphi}
\newcommand{\N}{\mathcal N}
\newcommand{\ca}{\mathcal C}
\newcommand{\bzero}{\mathbf 0}
\newcommand{\bone}{\mathbf 1}
\newcommand{\sq}{\{-1,0,1\}^2}
\newcommand{\project}{\href{https://github.com/williamarendt/sardines-on-a-lattice}{\texttt{github.com/williamarendt/sardines-on-a-lattice}}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak\smallskip\noindent\ignorespaces}
\begin{document}
\thispagestyle{plain}
\noindent{\color{rust}\sffamily\small\bfseries SARDINE CELLULAR AUTOMATA\quad / \quad PAPER I}\par
\vspace{7pt}
\noindent{\color{deep}\fontsize{30}{35}\selectfont\bfseries Sardines on a Lattice I\par}
\noindent{\color{deep}\Large Rule Classes and the Dynamics of Rule 3240\par}
\vspace{9pt}
\noindent{\sffamily\large\bfseries Enyan Li}\par
\nobreak\vspace{1.5pt}
\noindent{\small\sffamily East China Normal University, Shanghai\quad
\href{mailto:lienyan6@gmail.com}{lienyan6@gmail.com}}\par
\smallskip\noindent{\color{sea}\rule{\linewidth}{0.7pt}}
\begin{abstract}
In a Sardine Cellular Automaton, the number of occupied neighbours tells each occupied cell where to send a signal. Arrivals merge, and every cell with count zero is occupied at the next tick. We separate the counting neighbourhood, allowed destinations and symmetries to give a common rule catalogue for several lattices. On the square grid, the eight-direction bijections form 5,040 classes. We characterize their common fixed points, count the deletion patterns that a periodic array repairs in one tick, and classify the first response of every class to one vacancy. For rule 3240, one vacancy on the occupied plane opens a front of exactly $2t+1$ holes at time $t$. Every nonempty finite set of holes grows without bound. A finite nonempty set of empty columns in an otherwise occupied plane generates a travelling wave with a stabilizing interior. We ask which of these behaviours persist across the catalogue and whether one vacancy produces quadratically many holes.
\end{abstract}
\begingroup\small
\noindent{\sffamily\bfseries\color{sea}Research process}\enspace
Enyan Li proposed the model, formulated the questions and directed the investigation. ChatGPT 6 Astra was the model used in the main exploratory sessions. It developed much of the analysis and contributed proof drafts, code, experiments and writing.
\par\endgroup
\section{A moving school}\label{sec:intro}
A school of sardines stretches, splits and comes together again. How much of that motion could we see in a world where no individual sardine ever moves? Imagine recording just one bit at each site. Two signals can reach the same site, and a site can fill without receiving a signal. The school moves. No fish needs a persistent identity.

Remove one occupied cell. In a sea of occupied cells the gap opens a growing front. In an array of cells spaced two units apart in both directions, the missing cell returns in one tick and the array is intact. Both experiments use exactly the same rule.

\begin{figure}[htbp]
\centering
\begin{tabular}{@{}ccc@{}}
\includegraphics[width=.272\linewidth]{early.png}&
\includegraphics[width=.272\linewidth]{middle.png}&
\includegraphics[width=.272\linewidth]{late.png}\\
$t=8$&$t=32$&$t=128$
\end{tabular}
\caption{One vacancy under rule 3240. Each panel shows the entire box $[-t,t]\times[0,2t]$ at its own scale. Occupied cells are dark. Holes are pale, with their top row highlighted.}
\label{fig:hole}
\end{figure}

\smallskip
\noindent{\small\sffamily\color{sea}\textbf{Code and experiments}\quad\project}\par
\clearpage
\subsection{What belongs to a rule?}
These two experiments suggest a way to organize the subject. First specify which cells a source sees and where it may send a signal. Then ask what changes when the same counts are assigned to different directions. Finally, hold the rule fixed and change the background. The distinction matters even on a square grid. A quarter turn of the whole experiment changes only its coordinates. Rotating the direction table alone can turn a stationary stripe into an oscillating one.

Sections~\ref{sec:table} and~\ref{sec:rank} define Sardine Cellular Automata (SCA) and their numbering. We give examples on lines, planar tilings and cubes. The catalogue makes two sorts of comparison possible. Section~\ref{sec:common} identifies fixed configurations shared by all 5,040 square classes in every orientation, then separates the classes by their first response to a vacancy. Section~\ref{sec:front} follows the upper edge of the disturbance for rule 3240 and finds a group of twelve classes with the same edge law. Section~\ref{sec:strip} asks how much of the motion of an entire column can be predicted from a few table entries. Sections~\ref{sec:evidence} and~\ref{sec:questions} give finite observations and problems for the series.

\subsection{Related work}
Packard and Wolfram studied growth and pattern formation in two-dimensional cellular automata \cite{PW}. Adamatzky, Ju\'arez Mart\'inez and Seck Tuoh Mora surveyed localizations in binary reaction--diffusion rules \cite{AJM}. In a binary outer-totalistic update, the target uses its own state and a neighbour count. Here each \emph{source} uses its count to choose a destination. Two targets with identical local counts may receive different signals.

Two particle descriptions illuminate this choice. Moreira, Boccara and Goles developed particle representations for conservative and monotone automata \cite{MBG}. Hellouin de Menibus and Sablik studied coalescing structures that emerge during evolution \cite{HS}. Our signals last one tick. The table prescribes their motion, and spontaneous births and merged arrivals can change the population in either direction.

The comparison of tables uses group orbits. Schaller and Svozil study reflection and state permutations in one-dimensional rule spaces \cite{SS}. Here spatial transformations act on ports and cell types while each integer count retains its meaning. For perturbations, Pivato studies defects in invariant backgrounds \cite{Pivato}, and Baetens and Gravner distinguish the extent of a disturbance from its intensity \cite{BG}. Our front and area measurements track actual differences between two configurations. Several signals arriving at a cell can conceal a change in one of them.
\clearpage
\section{The Sardine framework}\label{sec:table}
\subsection{From a neighbourhood count to an arrival}
Let $\Omega$ be a set of cells and let $S\subseteq\Omega$ record the occupied cells at one tick. Each cell $x$ has a type $\tau(x)$ fixed by the geometry. Its \emph{counting template} $N_{\rm c}(x)$ lists $K$ neighbours, excluding the centre, and its \emph{movement template} $D(x)$ lists $q$ possible outgoing directions, called ports. The sizes can depend on the type. A table $\ph_\tau$ sends each integer from 1 to $K$ to one of the $q$ ports. Cells of the same type share the same table in their local frames.

A boundary convention $\mathcal B$ supplies a value $\widetilde{\mathbf1_S}(y)$ for each counting position and a destination $\pi_{\mathcal B}(x,d)\in\Omega\cup\{\dagger\}$ for each move. The symbol $\dagger$ means that the signal escapes. Using only the old configuration, set
\[
 k_S(x)=\sum_{y\in N_{\rm c}(x)}\widetilde{\mathbf1_S}(y),\qquad
 d_S(x)=
 \begin{cases}
 x,& k_S(x)=0,\\
 \pi_{\mathcal B}(x,\ph_{\tau(x)}(k_S(x))),& k_S(x)>0.
 \end{cases}
\]
Every occupied cell emits one signal. An empty cell with no occupied neighbour gives a birth. The synchronous update is
\begin{equation}\label{eq:update}
 \begin{aligned}
 I(S)&=\{d_S(x):x\in S,\ d_S(x)\ne\dagger\},\\
 B(S)&=\{x\in\Omega\setminus S:k_S(x)=0\},\\
 F(S)&=I(S)\cup B(S).
 \end{aligned}
\end{equation}
Thus an isolated occupied site stays occupied, an isolated empty site fills, and an empty site with positive count needs an arrival to fill. Crossing paths have no effect on one another. Arrivals at the same cell merge. For a single translated template we use $\ph(0)=0$ and $d_S(x)=x+\ph(k_S(x))$ before applying any boundary convention.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.46cm,y=-.46cm]
\foreach \k/\lbl in {0/{Occupied neighbours},1/{Three signals},2/{Next state}}{
 \begin{scope}[shift={(\k*7,0)}]
 \fill[deep!4] (-.5,-.5) rectangle (4.5,4.5);
 \ifnum\k=0
  \fill[deep] (.5,1.5) rectangle (3.5,2.5);
  \foreach \x/\num in {1/1,2/2,3/1}{\node[font=\sffamily\bfseries\small,text=white] at (\x,2){\num};}
 \fi
 \ifnum\k=2
  \fill[sea!63](-.5,-.5)rectangle(4.5,.5);
  \fill[sea!63](-.5,3.5)rectangle(4.5,4.5);
  \foreach \x in {2,4}{\fill[deep](\x-.5,.5)rectangle(\x+.5,1.5);}
 \fi
 \foreach \i in {0,...,5}{
  \draw[gray!48,thin](-.5+\i,-.5)--(-.5+\i,4.5);
  \draw[gray!48,thin](-.5,-.5+\i)--(4.5,-.5+\i);
 }
 \ifnum\k=1
  \foreach \i/\j in {1/2,2/2,3/4}{
    \fill[deep](\i,2)circle[radius=1.9pt];
    \draw[->,>=stealth,rust,line width=1pt,shorten >=1pt,shorten <=2pt](\i,2)--(\j,1);}
 \fi
 \node[font=\small\sffamily,text=deep] at (2,5.32){\lbl};
 \end{scope}
}
\end{tikzpicture}
\caption{One tick on a $5\times5$ torus. Count one sends northeast and count two sends north, as in rule 3240. Two signals meet. The two outer rows fill by birth (teal), giving ten births and two distinct arrival sites (dark).}\label{fig:step}
\end{figure}

\paragraph{Population balance.}
On a finite domain let $E$ count escapes and let $m_y$ count arrivals at $y$, including stays. Put $L=\sum_y(m_y-1)_+$, where $a_+=\max(a,0)$. Counting the emitted signals and then the distinct occupied sites gives
\begin{equation}\label{eq:mass}
 |F(S)|-|S|=|B(S)\setminus I(S)|-E-L .
\end{equation}
If every move to a different cell $y$ comes from a counting neighbour of $y$, then $B(S)\cap I(S)=\varnothing$. With longer moves, a birth and an arrival can coincide. Equation~\eqref{eq:mass} counts that site once. In Figure~\ref{fig:step} the population changes from 3 to $3+10-1=12$.

\paragraph{What can affect one output?}
On a translation lattice write $N_{\rm c}$ and $D$ for offset sets and put $N^+=N_{\rm c}\cup\{0\}$, $D^+=D\cup\{0\}$. A target $y$ needs to inspect at most
\begin{equation}\label{eq:stencil}
 y-D^++N^+=\{y-d+n:d\in D^+,\ n\in N^+\}.
\end{equation}
Indeed, possible sources lie at $y-d$, and each source consults its own state and its neighbours. Taking $d=0$ covers births. If counts and moves have radii $r$ and $s$ in the same translation-invariant metric, two inputs agreeing within radius $t(r+s)$ give the same output at $y$ after $t$ ticks. This follows by induction. Four axial neighbours for both operations give a diamond of 13 sites. Eight neighbours for both give a square of 25.

\subsection{Choosing a geometry and two templates}
The family record is $\ca=(d,G,N_{\rm c},D,A,H)$. It specifies the dimension, geometry, counting and movement templates, allowed tables $A$ and spatial equivalence group $H$. A geometry includes the coordinates, cell types and their local frames. Table~\ref{tab:geo} uses cells of a tiling as sites. In the planar cases two cells are adjacent when they share an edge. The choice of cells is important when comparing triangular and hexagonal tilings.

\begin{table}[htbp]\centering\small
\caption{Basic geometries. The last column gives the spacing of adjacent centres for cells of side length $\ell$. The planar entries use regular polygons.}\label{tab:geo}
\begin{tabular}{@{}llllc@{}}
\toprule
Key & Cells & Graph of centres & Neighbours & Spacing\\\midrule
\texttt{LN} & Intervals & Line & 2 & $\ell$\\
\texttt{TR} & Triangles, types $A,B$ & Honeycomb & 3 & $\ell/\sqrt 3$\\
\texttt{SQ} & Squares & Square grid & 4 & $\ell$\\
\texttt{HX} & Hexagons & Triangular lattice & 6 & $\sqrt3\,\ell$\\
\texttt{CU} & Cubes & Cubic lattice & 6 & $\ell$\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Graph and metric neighbourhoods.}
Write \texttt{E1} for shared facets and $\mathrm E_r$ for graph distances $1$ through $r$ in this adjacency graph. A single shell at distance $r$ needs its own template. A Euclidean ball needs a spacing convention and a choice of whether to include its boundary. With square centre spacing one, closed balls of radii $1$ and $\sqrt2$, with the centre removed, give the axial and Moore neighbourhoods.

On $\Z^d$ the axial template has $2d$ ports. The Moore template \texttt{M1} consists of the $3^d-1$ nonzero offsets with maximum norm one. In three dimensions \texttt{C18} keeps the six face neighbours and twelve edge neighbours by requiring $1\le\|v\|_1\le2$ within \texttt{M1}. Larger or irregular templates can be specified by finite offset lists for each cell type.

\paragraph{Two independent choices.}
For example, \texttt{SQ;M1;E1} counts eight neighbours and permits four moves. A diagonal occupied neighbour changes a source's count even though the source can only move along an axis. This gives $4^8$ unrestricted tables. Changing the count to \texttt{E1} leaves $4^4$ tables. Requiring a bijection then leaves $4!$. Keeping both template fields visible prevents a change in sensing range from silently changing the distance a signal can travel.

\subsection{Domains, seams and boundaries}
A box specifies which cells exist. For triangular cells an $m\times n$ index box containing both types has $2mn$ sites. An axial box of hexagons is a parallelogram in the plane. On $\Z^d$ a periodic domain is a quotient by a translation lattice. A rectangular two-dimensional example is $\Z/m\Z\times\Z/n\Z$.

Two choices complete a finite model. How does a cell count beyond an edge, and where does an outgoing signal land? Table~\ref{tab:edges} records them separately. For example, a northeast step from the top edge, away from the corners, is lost under \texttt{A0}, stays at the source under \texttt{ST0} and lands one step southeast under \texttt{R0C}. All three rules use exactly the same count there.

\begin{table}[htbp]\centering\small
\caption{Boundary conventions. A finite viewport on an infinite evolution uses \texttt{NONE}.}\label{tab:edges}
\begin{tabular}{@{}lll@{}}
\toprule
Key & Exterior used for counts & Destination of an outgoing signal\\\midrule
\texttt{NONE} & Actual infinite state & Ordinary destination\\
\texttt{P} & Periodic continuation & Wrap by the same identification\\
\texttt{A0} & Empty & Discard\\
\texttt{ST0} & Empty & Remain at the source\\
\texttt{R0C} & Empty & Reverse each escaping component\\
\texttt{CUSTOM} & Specified extension & Specified destination map\\\bottomrule
\end{tabular}
\end{table}

Component reflection assumes orthogonal axes, steps of at most one per coordinate and side lengths at least two. It handles both components at a corner. Mirror extension of the counts would change a different part of the model. Mixed boundaries require data for each face and for their intersections. A twisted seam also transports local frames. For the dynamics to descend from a covering lattice, the identified tables must agree after that change of frame.

On a small periodic domain several counting ports may reach the same site. Our periodic convention counts each port once, retaining multiplicity. Counting distinct sites defines another model. We assume both square-torus sides are at least five unless explicitly stated. A small repeating tile on the plane retains all eight ports. A finite view of an evolving exterior is determined by the initial data in its dependency region, as in \eqref{eq:stencil}.

\subsection{From a family to a measurement}
We distinguish five records. Each line below adds just the information required to answer the next question. A class has a standard orientation, and $g$ records a different orientation when needed.
\[
\begin{array}{@{}lll@{}}
\text{Family}&\ca=(d,G,N_{\rm c},D,A,H)&\text{Which tables are compared?}\\
\text{Rule}&\mathcal R=(\texttt{SCA1},\ca,j)&\text{Which representative?}\\
\text{Model}&\mathcal M=(\mathcal R,g,\Omega,\mathcal B)&\text{Where and in which frame?}\\
\text{Run}&\mathcal E=(\mathcal M,S_0)&\text{Which initial state?}\\
\text{Observation}&\mathcal O=(\mathcal E,t,\psi)&\text{Which quantity at which tick?}
\end{array}
\]
For instance, Figure~\ref{fig:hole} uses the standard orientation, $\Omega=\Z^2$, boundary \texttt{NONE} and $S_0=\Z^2\setminus\{(0,0)\}$. Recording the hole set at tick 128 and recording its size are two observations of the same run. Changing to periodic wrap changes the model. A density such as $1/2$ specifies at most a parameter of an initial distribution. For a reproducible random run we retain the sampled bitmap.
\clearpage
\section{Equivalence classes and rule numbers}\label{sec:rank}
\subsection{Encoding a direction table}
We write
\[
 \texttt{SCA1[}d\texttt{;}G\texttt{;}N_{\rm c}\texttt{;}D\texttt{;}A\texttt{;}H\texttt{;}j\texttt{]}
\]
for the $j$th class of the family $\ca=(d,G,N_{\rm c},D,A,H)$. The protocol fixes \eqref{eq:update} and the following ordering. A bijective table of type \texttt{B} requires as many directions as positive counts. For ports $d_0,\ldots,d_{q-1}$ use the inverse word
\[
 w(\ph)=(\ph^{-1}(d_0),\ldots,\ph^{-1}(d_{q-1})).
\]
An unrestricted deterministic table of type \texttt{F} instead lists one-based destination indices in increasing count order. This permits repeated directions and unequal template sizes. For multiple types concatenate the words in type order. Use integer tuples when labels have several digits. The triangular types \texttt{BP} and \texttt{BI} below specify how two tables are coupled.

\paragraph{Canonical orientation.} Spatial changes act on the ports and cell types, leaving every count label unchanged. Set
\[
 w_*=\min_{g\in H}^{\rm lex}w(g\cdot\ph).
\]
Here $g\cdot\ph$ assigns the transformed port to the transformed source type at the same count. Applying $g$ to the entire configuration permutes neighbour counts, births and destinations consistently, so
\[
 F_{g\cdot\ph}(gS)=gF_\ph(S).
\]
This is a conjugacy when the domain and its boundary are transformed as well. A symmetry of a fixed table must in addition preserve that table. Sort the distinct minima lexicographically and start the ranks at one. A rank is local to its family. Adding a family leaves earlier ranks unchanged.

The identifier records the protocol and the family as well as the rank. A change to the update mechanism or to the ranking convention would need a new protocol version. A larger catalogue of geometries requires only new families.

\subsection{Counting the classes}
\begin{proposition}\label{prop:burnside}
For a single cell type, suppose $H$ acts faithfully on $q$ ports. Let $b(g)$ be the number of ports fixed by $g$. The numbers of classes for bijective tables and unrestricted tables with $K$ positive counts are respectively
\[
 N_{\tt B}=\frac{q!}{|H|}\quad(K=q),\qquad
 N_{\tt F}=\frac{1}{|H|}\sum_{g\in H} b(g)^K .
\]
\end{proposition}
\begin{proof}
A symmetry fixing a bijection fixes every port and hence is the identity. All orbits have size $|H|$. For a general table fixed by $g$, each count can independently use any one of the $b(g)$ fixed ports. Averaging the resulting fixed-table counts over $H$ gives the second formula by Burnside's lemma.
\end{proof}

In the mixed example \texttt{SQ;M1;E1}, the identity fixes all four axial ports. Two reflections fix two each and the five other symmetries fix none. Thus the $4^8$ tables form $(4^8+2\cdot2^8)/8=8256$ classes. Repeated directions allow nontrivial stabilizers. For eight-direction bijections, using just the four rotations would give $8!/4=10080$ classes. Including reflections gives $5040$. A $45^\circ$ rotation does not preserve the lattice.

\subsection{Port orders and examples}
The orders of $D_m$ and the full signed permutation group $O_h$ in three dimensions are $2m$ and 48. For a cubic lattice, restricting $O_h$ to proper rotations halves its order. Table~\ref{tab:families} uses the full groups. Single-type bijections on any of the listed templates admit the same ranking algorithm even when enumerating the whole catalogue is impractical.

\begin{table}[htbp]\centering\small
\caption{Selected families with the same counting and movement templates. The last two counts are given symbolically.}\label{tab:families}
\begin{tabular}{@{}llcccr@{}}
\toprule
Geometry & Key & Template & Table & Group & Classes\\\midrule
Line & LN & $\mathrm E_1$ & B & $C_2$ & 1\\
Line & LN & $\mathrm E_1$ & F & $C_2$ & 2\\
Line & LN & $\mathrm E_2$ & B & $C_2$ & 12\\
Square & SQ & $\mathrm E_1$ & B & $D_4$ & 3\\
Square & SQ & $\mathrm M_1$ & B & $D_4$ & 5,040\\
Triangle & TR & $\mathrm E_1$ & BP & $D_6$ & 1\\
Triangle & TR & $\mathrm E_1$ & BI & $D_6$ & 5\\
Hexagon & HX & $\mathrm E_1$ & B & $D_6$ & 60\\
Cube & CU & $\mathrm E_1$ & B & $O_h$ & 15\\
Cube & CU & $\mathrm C_{18}$ & B & $O_h$ & $18!/48$\\
Cube & CU & $\mathrm M_1$ & B & $O_h$ & $26!/48$\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Port orders.}
On the line use $(-r,\ldots,-1,1,\ldots,r)$, giving $(2r)!/2$ bijective classes. On a square start at north and proceed clockwise in quarter or eighth turns. The three four-port representatives are $\w{1234},\w{1243},\w{1324}$. They distinguish which of the labels 2, 3 or 4 lies opposite label 1. For hexagons take axial offsets
$(1,0),(0,1),(-1,1),(-1,0),(0,-1),(1,-1)$, with axes at $60^\circ$. Canonical words start with 1 and have second label smaller than last. On the cube take $+x,+y,+z,-x,-y,-z$, then append edge offsets and finally corner offsets, each additional group sorted lexicographically.

\paragraph{Two triangular cell types.}
A triangle $A(i,j)$ has neighbours $B(i,j),B(i-1,j),B(i,j-1)$ in that order. The reverse list for $B(i,j)$ is $A(i,j),A(i+1,j),A(i,j+1)$. The planar symmetries permute both port lists simultaneously and may exchange the two cell types. Opposite coupling (\texttt{BP}) means equal inverse words in these frames, giving a single orbit. For independent bijections (\texttt{BI}), a simultaneous port permutation normalizes the first word to $\w{123}$. Exchanging the types and normalizing again inverts the second permutation. The five possible second words, modulo inversion, are
\[
 \w{123},\quad\w{132},\quad\w{213},\quad\w{231},\quad\w{321}.
\]
Their orbit sizes are respectively $6,6,6,12,6$, accounting for all 36 pairs. Restricting the group to type-preserving symmetries would give six classes.

The single orbit for \texttt{BP} and the first orbit for \texttt{BI} describe the same local dynamics. Their family keys differ because the admissible pairs differ. In this sense the catalogue also records which comparisons a rule belongs to.

\clearpage
\subsection{Which table is 3240?}
Use square coordinates $(r,c)$ increasing south and east. The eight ports have order
$(N,NE,E,SE,S,SW,W,NW)$. A quarter turn advances two ports. The least axial label must be at north, and reflection then puts the smaller of the two neighbouring diagonal labels at northeast. These two conditions select a unique word per orbit. The rank of $\w{21876543}$ can now be read off by hand. Exactly $7!/2=2520$ canonical words start with 1. The next group has prefix $\w{21}$, for which every ordering of the remaining six labels is canonical. Its last word has those six labels in descending order. Its rank among the $8!/8=5040$ words is therefore
\[
 2520+6!=3240.
\]
The short name is \texttt{SCA1:SQ8:3240}. In full,
\[
 \texttt{SCA1[2;SQ;M1;M1;B;D4;3240]}
 \quad\text{has the following table.}
\]
\begin{center}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Count & 0&1&2&3&4&5&6&7&8\\
Destination & stay & NE&N&NW&W&SW&S&SE&E\\\bottomrule
\end{tabular}
\end{center}
For example, reading the positive counts in the order $NW,N,NE,E,SE,S,SW,W$ gives the reflected version of this rule. Transforming an experiment to its canonical frame requires the same reflection of initial data, boundaries and observations. We use the canonical frame throughout.

\paragraph{Two more identifiers.}
The fourth class \texttt{SCA1[2;TR;E1;E1;BI;D6;4]} has inverse words $(\w{123},\w{231})$. A $32\times32$ periodic index box gives 2,048 triangles. For \texttt{SCA1[2;HX;E1;E1;B;D6;2]}, the inverse word is $\w{123465}$ and the same index ranges give 1,024 hexagons. The first example needs two cell types and the second needs only one.

\paragraph{When are two orbits equivalent?}
A rigid change of coordinates relates two tables by conjugacy. On a fixed domain only transformations respecting the domain and boundary yield symmetries of that model, and the table itself must be preserved. A quarter turn, for example, interchanges the side lengths of a rectangular torus. With the model fixed, one may still compare two states up to translation, or two trajectories up to a single spatial transformation and a time offset. Allowing a different transformation at every tick gives a weaker test. Section~\ref{sec:common} makes the distinction explicit for moving patterns.
\section{What the square classes share}\label{sec:common}
Let $V$ be the square lattice or an $m\times n$ torus. Set $Q=\sq$, $\N=Q\setminus\{0\}$ and $C(S)=S+Q$. Unless stated otherwise, $F$ denotes any of the $8!$ oriented bijections of the Moore neighbourhood. Since $B(S)=V\setminus C(S)$ and $I(S)\subseteq C(S)$,
\begin{equation}\label{eq:complement}
 V\setminus F(S)=C(S)\setminus I(S).
\end{equation}
This identity relates a forward step to a covering problem.

\subsection{Symmetry, transport and uniform states}
Both uniform states map to the occupied state. The empty state has no predecessor because a nonempty input sends at least one signal. On a finite torus any nonempty proper $S$ satisfies $|C(S)|>|S|\ge |I(S)|$ by connectivity, and $I(S)\ne\varnothing$. Thus every mixed state stays mixed. The full fixed point has basin exactly $\{\bzero,\bone\}$.

Let $T_vS=S+v$ and $\operatorname{Stab}(S)=\{v:T_vS=S\}$. Translation equivariance $FT_v=T_vF$ gives
$\operatorname{Stab}(S)\subseteq\operatorname{Stab}(F(S))$, with equality along a cycle. A torus configuration with stabilizer $K$ has $mn/|K|$ distinct translates. A relative return $F^p(S)=T_v S$ yields $F^{kp}(S)=T_{kv}S$. If $p$ is the least positive relative return time, the least ordinary period is $p$ times the order of $v$ in the translation group modulo $K$. Indeed every ordinary return is a return in the quotient and hence a multiple of $p$.

\begin{proposition}[Rigid translation]\label{prop:rigid}
If every empty site has an occupied neighbour and every occupied site has exactly $k$ occupied neighbours, then $F^t(S)=S+t\ph(k)$.
\end{proposition}
\begin{proof}
There are no births. Every source chooses the same displacement and translation preserves the two hypotheses.
\end{proof}
For rule 3240, alternating occupied and empty columns are fixed, alternating rows have period two and the checkerboard has period two. The respective occupied counts are $2,2,4$. On a torus each alternating coordinate needs even length. These examples already distinguish invariance of one rule from equivalence of differently oriented tables.

\subsection{Common fixed configurations}
\begin{theorem}\label{thm:common}
Let the counting and movement neighbours coincide on a connected simple $q$-regular graph, $q\ge1$. Assume that every table sends the full state to itself and that, at any vertex and any positive count, varying the table can select any neighbour. The common fixed configurations are exactly the full state and the maximal independent sets.

On a finite graph of order $M$, a fixed point of even one table has at least $M/(q+1)$ occupied sites. Equality holds exactly when their closed neighbourhoods partition the graph.
\end{theorem}
\begin{proof}
An independent set has stationary sources. Maximality means that each empty site has an occupied neighbour, so no birth occurs. Conversely, if a common fixed point has an occupied site with positive count, its destination can be chosen to be any of its neighbours by varying the table. All $q$ must be occupied. Repeating along adjacent pairs gives the full graph. Otherwise the occupied set is independent, and any undominated empty site would be born.

For any fixed point, even of one table, the closed neighbourhoods of its occupied sites cover the graph, since an uncovered site is born. Counting the $q+1$ vertices per set proves the bound, with equality exactly for a partition. Such a partition makes the centres independent and dominating, which also proves sufficiency.
\end{proof}

On a translation lattice with a symmetric template, every full-state move is a translation. The collection of all oriented bijections satisfies both hypotheses. For the Moore graph we obtain the bound $mn/9$, with equality precisely for partitions by the squares $x+Q$. This uses all orientations. Selecting just one representative per class can restrict the available moves at a given count.

The spacing-three lattice $C_3=3\Z^2$ attains density $1/9$ whenever both torus dimensions are divisible by three. At equality the centres form a radius-one perfect code for the maximum metric. On a square torus of side $q=3\ell$, $\ell\ge2$, the classification of Qureshi and Costa \cite[Corollaries 3.6 and 3.8]{QC} gives all such sets as
\[
 \{(a+3i,b_i+3j):i,j\in\Z/\ell\Z\}
 \quad\text{or their transposes},\qquad
 a,b_i\in\{0,1,2\}.
\]
Each orientation gives $3^{\ell+1}$ choices, and nine regular lattices occur in both. There are $6\cdot3^\ell-9$ labelled configurations. At $q=6,9,12,15$ this gives $45,153,477,1449$. The first count was also obtained by testing all $\binom{36}{4}=58905$ possible centre sets.

\begin{proposition}[Many common fixed points]
If $3\mid m$ and $6\mid n$, there are at least $2^{mn/18}$ common fixed points.
\end{proposition}
\begin{proof}
Partition the torus into $3\times6$ blocks. In the first row of each block independently occupy local columns $\{0,2,4\}$ or $\{0,3\}$. Consecutive gaps along an occupied row have lengths two or three, including across seams. The occupied rows are three apart, so the chosen set is independent and dominating.
\end{proof}

\subsection{Recovery after deletions}
Let $C$ be a maximal independent set, $E\subseteq C$ the erased sites and $N_C(x)=(x+\N)\cap C$ for $x\notin C$. Put $d_C(x)=|N_C(x)|$.

\begin{theorem}[One-step recovery]\label{thm:repair}
For every table on the Moore graph,
\begin{equation}\label{eq:repair}
 F(C\setminus E)=C\cup\{x\notin C:N_C(x)\subseteq E\}.
\end{equation}
On a torus the largest number of arbitrary deletions guaranteed to heal in one step is $r_C=\min_{x\notin C}d_C(x)-1$. Always $r_C\le1$, and on even-by-even tori $C_2=2\Z^2$ attains one.
\end{theorem}
\begin{proof}
The identity holds on any simple graph with the same counting and movement neighbours. The remaining sites stay, and every erased site has count zero and returns. An originally empty site fills precisely when it loses all of its neighbours in $C$. Deleting all neighbours of a least-covered site is the smallest possible failure.

Write $K=|C|$ and $M=mn$. Each sliding $2\times2$ square contains at most one member of $C$, so $4K\le M$. If every outside site had at least three neighbours in $C$, counting edges from $C$ would give $8K\ge3(M-K)$, contradicting $K/M\le1/4$. For $C_2$ the outside degrees are two and four.
\end{proof}

For $C_3$ every deletion produces eight extra sites after one step. The extra sets are disjoint. For $C_2$ divide the erased coordinates by two to obtain $\widehat E$. Exact recovery holds if and only if $\widehat E$ is independent in the four-neighbour square graph. An erased adjacent pair exposes its midpoint. Conversely, a newly filled square centre requires all four corners erased, which includes such a pair.

Under independent deletion with probability $p$, linearity of expectation gives
\[
 M^{-1}\mathbb E|F(C\setminus E)\mathbin\triangle C|
   = M^{-1}\sum_{x\notin C}p^{d_C(x)}.
\]
For $C_3$ the initial and next error densities in expectation are $p/9$ and $8p/9$. For $C_2$ they are $p/4$ and $p^2/2+p^4/4$. The new errors are additions with dependent locations, so the formula cannot be iterated under the same independence assumption.

\paragraph{Counting restricted preimages.}
Take a $2h\times2w$ torus, with $h,w\ge3$. Denote the four-neighbour $h\times w$ torus by $\mathcal T_{h,w}$ and its number of independent sets by $I(\mathcal T_{h,w})$. For cyclic binary rows $a,b$ of length $w$ with no adjacent ones let $T_w(a,b)$ be one if the supports are disjoint and zero otherwise. Using the row transfer method for grid independent sets \cite{CW}, with periodic closure in both directions, the recovery criterion gives
\[
 \#\{S\subseteq C_2:F(S)=C_2\}=I(\mathcal T_{h,w})=\tr(T_w^h).
\]
Indeed a labelled torus is a compatible sequence of $h$ rows closed up at the seam. For $h=w=3,4,6,10$ the counts are respectively $34$, $743$, $2406862$ and $498819827260367617$. If $h,w$ are even, any subset of one checkerboard colour may be erased. Consequently $|F^{-1}(C_2)|\ge 2^{hw/2}=2^{M/8}$. The trace counts exactly the predecessors contained in $C_2$.

\subsection{The first tick after one vacancy}\label{sec:vacancy}
How quickly can two classes be distinguished? Start with a single hole at the origin of the occupied plane. In one tick only the last two entries of the forward table matter.

\begin{proposition}\label{prop:first}
Let $N$ be a finite symmetric set of nonzero offsets in $\Z^d$, used both for counting and for movement, with $K=|N|\ge2$. Let $v=\ph(K)$ and $u=\ph(K-1)$. The holes at time one are
\[
 H_1=\bigl(v+(N\cup\{0\})\bigr)\setminus(u+N).
\]
For square Moore bijections the following table gives the entire distribution.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Holes after one tick & 4 & 6 & 7 & 8\\\midrule
Ordered pairs $(u,v)$ & 16 & 20 & 16 & 4\\
Equivalence classes & 1,440 & 1,800 & 1,440 & 360\\\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
On the occupied lattice every source would send along $v$. Removing the origin removes its signal and changes the counts at precisely the sites of $N$. These sites now send along $u$. There is no birth. The missing destinations of the old translation, after removing those reached by redirected signals, give the formula.

For the square write $(a,b)$ for the sorted absolute coordinate differences of $u$ and $v$, with $a\le b$. The squares $v+Q$ and $u+Q$ overlap in $(3-a)(3-b)$ cells. The point $u$ is missing from $u+N$ and lies in $v+Q$ exactly when $b\le1$. Hence
\[
 |H_1|=9-(3-a)(3-b)+\mathbf1_{\{b\le1\}} .
\]
For $(a,b)=(0,1),(0,2),(1,1),(1,2),(2,2)$ the multiplicities among ordered pairs are $16,12,8,16,4$. To see this, each of the four axial choices of $v$ contributes $(2,1,2,2,0)$ and each diagonal choice contributes $(2,2,0,2,1)$. Each pair extends to $6!$ tables. The hole count is constant on every eight-element orbit, giving the class counts above.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.45cm,y=-.45cm]
\foreach \k/\lbl in {0/{Missing arrivals},1/{New arrivals},2/{Holes at $t=1$}}{
 \begin{scope}[shift={(\k*7,0)}]
 \fill[deep!4] (-1.5,-2.5) rectangle (3.5,2.5);
 \ifnum\k=0
  \fill[rust!47](-.5,-1.5) rectangle (2.5,1.5);
 \fi
 \ifnum\k=1
  \fill[sea!67](-.5,-.5) rectangle (2.5,2.5);
  \fill[deep!4](.5,.5) rectangle (1.5,1.5);
 \fi
 \ifnum\k=2
  \fill[deep](-1.5,-2.5) rectangle (3.5,2.5);
  \fill[rust!35](-.5,-1.5) rectangle (2.5,-.5);
  \fill[rust!35](.5,.5) rectangle (1.5,1.5);
 \fi
 \foreach \i in {0,...,5}{
  \draw[gray!48,thin](-1.5+\i,-2.5)--(-1.5+\i,2.5);
  \draw[gray!48,thin](-1.5,-2.5+\i)--(3.5,-2.5+\i);
 }
 \draw[white,line width=1.55pt](0,0) circle[radius=2.35pt];
 \draw[deep,line width=.55pt](0,0) circle[radius=2.35pt];
 \node[font=\small\sffamily,text=deep] at (1,3.35){\lbl};
 \end{scope}
}
\end{tikzpicture}
\caption{Rule 3240 sends a full neighbourhood east and a count of seven southeast. The ring marks the original vacancy. Five of the nine destinations on the left receive a redirected signal in the middle panel. Four holes remain.}\label{fig:first}
\end{figure}
For rule 3240 the four holes are $(-1,0),(-1,1),(-1,2)$ and $(1,1)$. The top three form the beginning of the front in Figure~\ref{fig:hole}. The rest of the table enters as the disturbance grows.

\section{A front that cannot heal}\label{sec:front}
We now fix rule 3240 in its standard orientation on $\Z^2$. Let $H_t$ be the set of holes at time $t$ in an otherwise occupied plane. A site $x$ receives a signal from its western neighbour if that neighbour and its eight neighbours are occupied. Thus
\begin{equation}\label{eq:cone}
 H_{t+1}\subseteq H_t+(0,1)+Q.
\end{equation}
In particular no hole can propagate west of the initial left edge. For arbitrary pairs of configurations the difference set after $t$ steps lies within maximum distance $2t$ of the initial difference set by the local radius bound.

\subsection{The upper edge}
For a finite nonempty hole set let $r_0$ be its least row index and let $A,B$ be the column sets of holes on rows $r_0,r_0+1$. Define
\[
 D(A,B)=\{j:j,j+2\in A,\ j+1\notin A,\ \{j,j+1,j+2\}\subseteq B\}.
\]
\begin{lemma}\label{lem:top}
The holes on row $r_0-1$ after one step have column set
\[
 A'=(A+\{0,1,2\})\setminus D(A,B).
\]
No hole lies above that row.
\end{lemma}
\begin{proof}
For a target $(r_0-1,j)$ the usual western source still sends east unless one of its three lower neighbours is a hole. In that case the count is 5, 6 or 7, and the signal turns downwards. This gives precisely the candidates $A+\{0,1,2\}$. A source above row $r_0-1$ has count 8. On row $r_0-1$ there is no birth, stay or westward signal. An occupied site on row $r_0$ has at least three occupied neighbours above it, excluding counts 1 and 2. The only remaining arrival is from $(r_0,j+1)$ travelling northwest at count 3. This requires the site itself occupied, both horizontal neighbours empty and the three sites below empty. These conditions give $D(A,B)$. The upper bound follows from \eqref{eq:cone}.
\end{proof}

\begin{theorem}[Persistent expansion]\label{thm:front}
Every finite nonempty $H_0$ produces a nonempty $H_t$ for all $t$. Its top row advances upwards one unit per step. For the hole columns $A_t$ in that row and $c_0=\max A_0$,
\[
 |A_{t+1}|\ge |A_t|+2,\qquad
 [c_0,c_0+2t]\cap\Z\subseteq A_t,\qquad \max A_t=c_0+2t.
\]
In particular, this orbit cannot become periodic even up to translation.
\end{theorem}
\begin{proof}
List $A=\{a_1<\cdots<a_s\}$ and write $\delta_i=a_{i+1}-a_i$. The dilated set has size $3+\sum_i\min(3,\delta_i)$. Each deletion in Lemma~\ref{lem:top} uses a distinct gap of length two. Subtracting these contributions still leaves at least $s+2$ positions. Every point in a consecutive suffix ending at $a_s$ survives because no member starts a gap of length two. Dilation extends it by two places on the right. Induction from the rightmost hole proves the claims. Translation preserves the number of top-row holes, whereas every step increases it. Hence no relative return is possible.
\end{proof}

\begin{corollary}[Twelve classes with the same upper edge]\label{cor:twelve}
The edge recurrence and Theorem~\ref{thm:front} hold in a suitable orientation for at least twelve distinct square classes.
\end{corollary}
\begin{proof}
Keep $\ph(8)=E$, $\ph(3)=NW$ and $\ph(4)=W$. Assign counts $1,2$ to $N,NE$ in either order and counts $5,6,7$ to $SW,S,SE$ in any order. In Lemma~\ref{lem:top} the last three counts only need to point downwards. Counts one and two cannot occur at a source on the old top row that sends upwards. All other cases are unchanged. The $2!\,3!$ resulting tables are inequivalent. A symmetry relating any two must fix east and preserve the set of three downward directions, forcing the identity.
\end{proof}

For a single hole at the origin, \eqref{eq:cone} and Theorem~\ref{thm:front} give the exact top row
\[
 \{c:(-t,c)\in H_t\}=\{0,1,\ldots,2t\},\qquad
 2t+1\le |H_t|\le(2t+1)^2 .
\]
Other edges need not advance at the extremal speed. For $H_0=\{(0,0),(-1,1),(-1,3)\}$ the largest row index is still zero after one step.

\begin{corollary}
Every finite nonempty occupied seed on an otherwise empty plane has a trajectory that never reaches the full state and is never eventually periodic up to translation.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:complement} gives a finite set $H_1=(S+Q)\setminus I(S)$. Since $|S+Q|>|S|\ge|I(S)|$, it is nonempty. Theorem~\ref{thm:front} applies from time one.
\end{proof}

\subsection{Missing patterns and merging histories}
\begin{proposition}
No one-step image contains an empty $5\times5$ square. Rule 3240 admits an empty $4\times4$ square in a one-step image.
\end{proposition}
\begin{proof}
If $x+Q$ contains an occupied source, its destination lies in $x+\{-2,\ldots,2\}^2$. Otherwise $x$ fills. This proves the exclusion for all square bijections. For sharpness take the occupied seed
\[
 S=\{(0,2),(0,5),(1,1),(2,1),(3,0),(3,1),(3,4),(4,0),(4,4)\}.
\]
Every site of $[1,4]^2$ lies in $S+Q$ and every destination lies outside the square, as direct evaluation of the nine counts confirms. Apply \eqref{eq:complement}.
\end{proof}
On a torus, counting all translates gives the one-step density lower bound $1/25$. The optimal density bound does not follow from sharpness of the square size.

On the full binary shift over $\Z^2$, the Garden of Eden theorem equates nonsurjectivity with the existence of two distinct configurations with the same image that differ at only finitely many sites \cite{GOE}. Here we can exhibit such a pair inside a $3\times3$ window and then repeat it on a torus.

Two distinct occupied seeds, written with zeros outside the displayed window, are
\[
 P=\begin{pmatrix}1&0&0\\0&1&0\\1&0&1\end{pmatrix},
 \qquad P'=\begin{pmatrix}1&0&0\\1&0&1\\1&0&1\end{pmatrix}.
\]
With upper left corner $(0,0)$, $I(P)=\{(-1,1),(0,0),(1,1),(1,3)\}$. Passing to $P'$ adds precisely $(0,3)$ to both $I(P)$ and $C(P)$. Equation~\eqref{eq:complement} gives identical outputs. The extra site is occupied by birth in one history and by transport in the other. Among all 512 seeds in a $3\times3$ window, 508 images have a single such predecessor and two images have two each.

\begin{proposition}
When $5\mid m,n$, there exists a target on the $m\times n$ torus with at least $2^{mn/25}$ predecessors under rule 3240.
\end{proposition}
\begin{proof}
Pad either seed with one empty ring and tile with these $5\times5$ blocks. The closed neighbourhood of each seed is confined to its block. Consequently the choices do not interact and the common output tile has rows
$\w{00111},\w{01001},\w{00101},\w{00000},\w{00000}$. Each block contributes an independent binary choice.
\end{proof}
The two exponential bounds count predecessors of different targets. On a single $5\times5$ torus the padded $P$ has transient length 277 followed by a cycle of least period five. Each cycle state has seven occupied sites. Testing all 25 translations shows that the first cycle state cannot be translated into its successor.
\section{Waves and travelling strips}\label{sec:strip}
\subsection{A reduction shared by 1,080 classes}
A configuration constant along vertical lines is invariant under vertical translation. Translation equivariance preserves this property at every tick. Write $(Jx)_{r,j}=x_j$ for such a configuration. At an occupied site the two vertical neighbours are occupied and each adjacent occupied column contributes three more. Thus only counts $2,5,8$ matter for transport. Write $b_k$ for the horizontal component of $\ph(k)$, positive to the east. The induced rule on columns uses only $(b_2,b_5,b_8)$. A vertical offset changes no arrival column, and arrivals fill that entire column. An empty column fills spontaneously exactly when both adjacent columns are empty.

\begin{proposition}\label{prop:stripclasses}
Exactly 1,080 of the 5,040 square classes admit an orientation with
$(b_2,b_5,b_8)=(0,-1,1)$, the triple for rule 3240.
\end{proposition}
\begin{proof}
The direction for count two must be axial. Once this axis is chosen as the column direction, the other two ports must have nonzero projections of opposite signs. There are four choices of $\ph(2)$, six choices of $\ph(5)$ off this axis and three choices of $\ph(8)$ on the opposite side. A reflection can put $\ph(5)$ on the left. The five unused counts have $5!$ assignments. This test uses the axis determined uniquely by $\ph(2)$ and is invariant under $D_4$. Dividing $4\cdot6\cdot3\cdot5!$ by eight gives the claim.
\end{proof}

For every such orientation $FJ=JG$, where
\begin{equation}\label{eq:f}
 (Gx)_j=f(u,v,w,z,s)=(\neg v\land\neg z)
       \lor\bigl(z\land(w\oplus s)\bigr)\lor(u\land v\land w)
\end{equation}
and $(u,v,w,z,s)=(x_{j-2},x_{j-1},x_j,x_{j+1},x_{j+2})$. The three terms cover a zero horizontal count, an arrival from the right and an arrival from the left. In particular, these classes agree on the entire strip experiment even when they behave differently on finite patches of the plane. We work in the orientation of rule 3240 below.

\subsection{Pointwise convergence and an exact wave}
\begin{theorem}\label{thm:lex}
If $x$ is identically one sufficiently far to the left, $G^t x$ increases weakly in left-to-right lexicographic order and converges pointwise to a fixed configuration.
\end{theorem}
\begin{proof}
The all-one left ray persists by the term $uvw$ in \eqref{eq:f}. Suppose $i$ is the first changed site, and use the five variables of \eqref{eq:f} centred at $i$. It suffices to exclude a change from $w=1$ to zero. If $uv=\w{11}$ then $uvw=1$. If $uv=\w{10}$, the unchanged zero at $i-1$ forces $wz=0$, hence $z=0$ and the first term holds. If $uv=\w{01}$, the output at $i-2$ equals $w$, contradicting its unchanged zero. Finally, if $uv=\w{00}$, the unchanged zero at $i-1$ forces $w=1,z=0$, again giving the first term. Thus every first change increases the word. Each finite prefix starting at the fixed ray has finitely many values and eventually stabilizes. Locality makes the pointwise limit fixed.
\end{proof}

\begin{theorem}[Finite sets of empty columns]\label{thm:wave}
Let $D_t=\{j:(G^t x)_j=0\}$ and suppose $D_0$ is finite and nonempty, with $\ell=\min D_0$, $m=\max D_0$ and $L=m-\ell+1$. For every $t\ge1$,
\begin{align*}
 D_t&\subseteq[\ell,m+2t],\\
 D_t\cap(m,\infty)&=\{m+1,m+3,\ldots,m+2t-1\}\cup\{m+2t\}.
\end{align*}
The core $[\ell,m]$ stabilizes by time $2^L+1$. For some $0\le K\le L$, eventually $|D_t|=t+1+K$. For $D_0=\{0\}$ the exact answer at every $t\ge1$ is $\{1,3,\ldots,2t-1\}\cup\{2t\}$.
\end{theorem}
\begin{proof}
The left ray persists. Substitution at the rightmost zero makes it one, creates zeros at $m+1,m+2$ and leaves every site further right occupied. Thereafter the final pair of zeros is preceded and followed by a one. It becomes $\w{01}$ at the two former zeros and creates a new pair two positions to the right. In the alternating region a zero followed by $\w{10}$ stays zero and a one between zeros stays one. These observations prove the tail by induction. For a singleton the original site remains occupied by the left-ray property.

From time two on the core has fixed exterior inputs $\w{11}$ on the left and $\w{01}$ on the right. Its updates are autonomous. Every nontrivial core update strictly increases its lexicographic value by Theorem~\ref{thm:lex}. At most $2^L-1$ increases are possible. Add the $K$ remaining core zeros to the $t+1$ tail zeros.
\end{proof}

\begin{figure}[htbp]\centering
\includegraphics[width=.76\linewidth]{wave.png}
\caption{One empty column. Each horizontal row represents one time, from $t=0$ to $14$ downwards. Columns run from $-3$ to 31. The highlighted empty site advances two positions per tick while the alternating pattern behind it stabilizes.}
\label{fig:wave}
\end{figure}

\paragraph{Counting the possible fixed cores.}
With the exterior bits just specified let $A_L$ count fixed words of length $L$. Extend the left boundary by ones and the right boundary by $\w{0101}\cdots$. The first exterior zero and one on the right are fixed for any core. In the extended word a middle zero in $\w{000}$ or a leading zero in $\w{011}$ must fill. Conversely, if both words are absent, a zero stays empty by \eqref{eq:f}. An occupied column with a zero on its left has a zero on its right, and one with an occupied left neighbour has two occupied columns to its left. In either case it stays occupied. Hence from the first zero through the appended $\w{01}$ the word is a concatenation of $\w{01}$ and $\w{001}$. Conversely each such concatenation of length $2$ through $L+2$, preceded by the necessary ones, is valid. If $c_n$ counts compositions with parts 2 and 3, then $A_L=\sum_{n=2}^{L+2}c_n$. Hence
\[
 A_0=1,\quad A_1=2,\quad A_2=3,\quad A_L=A_{L-2}+A_{L-3}+2\ (L\ge3),
\]
\[
 \sum_{L\ge0}A_Lz^L=\frac{1+z}{(1-z)(1-z^2-z^3)}.
\]

\paragraph{Truncating an empty column.}
Replacing the entire empty column by a vertical segment of length $L$ gives agreement with the infinite-column solution at time $t$ on at least $L-4t$ rows, by the radius-two bound. Thus $|H_t|\ge(L-4t)(t+1)$ when $t\ge1$ and $L>4t$. This estimate has a finite time horizon for fixed $L$.

\subsection{Three spatial constraints}
A column word is spatially periodic if it repeats a finite word. With left shift $(\sigma x)_i=x_{i+1}$, the three cases have a short description.
\begin{proposition}\label{prop:travel}
Apart from the full state, the spatially periodic solutions of $Gx=x$, $Gx=\sigma x$ and $Gx=\sigma^{-1}x$ are respectively the cyclic concatenations of $\w{10},\w{100}$, the cyclic concatenations of $\w{110},\w{1100}$ and the phases of $(\w{1110})^\infty$.
\end{proposition}
\begin{proof}
Use the de Bruijn graph construction \cite{McI}. Take four-bit vertices and draw the edge $uvwz\to vwzs$ for each five-bit word with $f(u,v,w,z,s)$ equal to $w$, $z$ or $v$ as required. A spatially periodic solution traces a closed walk. Evaluating the 32 input words gives, besides the loop at $\w{1111}$, the following cycles whose union gives the internal edges of each component containing a cycle. Arrows back to the initial vertex are included.
\[
\begin{array}{ll}
w & \w{1010}\to\w{0101}\to\w{1010},\\
  & \w{1010}\to\w{0100}\to\w{1001}\to\w{0010}\to\w{0101}\to\w{1010},\\
  & \w{0010}\to\w{0100}\to\w{1001}\to\w{0010},\\[2pt]
z & \w{0110}\to\w{1101}\to\w{1011}\to\w{0110},\\
  & \w{0110}\to\w{1100}\to\w{1001}\to\w{0011}\to\w{0110},\\[2pt]
v & \w{0111}\to\w{1110}\to\w{1101}\to\w{1011}\to\w{0111}.
\end{array}
\]
In the first graph, apart from the full loop, successive ones are separated by one or two zeros, and every such cyclic concatenation satisfies the fixed equation. In the second case every circuit visits $\w{0110}$ and the two first returns encode precisely the two blocks. The last component is a single four-cycle.
\end{proof}

Let $X$ be the two-sided shift avoiding $\w{000}$, $\w{010}$ and $\w{111}$. Every one-run has length two and every zero-run has length one or two. Each occupied site of $JX$ has count five and every empty site has an occupied neighbour. Proposition~\ref{prop:rigid} therefore gives $FJ=J\sigma$ on all of $X$, including aperiodic words. On the ordered pairs $(\w{01},\w{11},\w{10},\w{00})$ its adjacency matrix is
\[
 T=\begin{pmatrix}0&1&0&0\\0&0&1&0\\1&0&0&1\\1&0&0&0\end{pmatrix},
 \qquad T^4=T+I,\qquad \det(xI-T)=x^4-x-1.
\]
The standard entropy and periodic-point formulas for a shift of finite type \cite{SD} give
\[
 h_{\rm top}(F|_{JX})=\log\lambda\simeq0.199460578,\qquad
 \lambda^4-\lambda-1=0,\quad\lambda>1.
\]
Writing $P_n=\tr(T^n)$ yields $P_0=4$, $P_1=P_2=0$, $P_3=3$ and $P_n=P_{n-3}+P_{n-4}$ for $n\ge4$. For $n\ge1$, $P_n$ counts points of period dividing $n$, and M\"obius inversion gives $n^{-1}\sum_{d\mid n}\mu(n/d)P_d$ orbits of least period $n$. At $7,12,17$ the respective counts are $1,0,2$. 

\paragraph{Unbounded periods on the plane and on tori.}
For $a,b\ge1$ take the periodically repeated word $(\w{110})^a(\w{1100})^b$. Its cyclic list of zero-runs contains exactly one transition from short to long, so it has no smaller spatial period than $3a+4b$. Each update shifts it by one column. Its least temporal period is consequently $3a+4b$ on the plane and on any torus of compatible width. In particular the construction realizes every integer at least 13, starting from $13,14,15$ and adding threes.

\subsection{Finite widths and relative motion}
For each width $n=5,\ldots,20$ we constructed the successor graph on all $2^n$ words. Remove vertices of indegree zero, propagating the maximum incoming depth to each successor. The remaining vertices form cycles. Walking each cycle gives its length. To obtain the least relative period, compare subsequent words with every rotation of the first. Table~\ref{tab:strip} shows a longest orbit at selected widths. The shift is measured to the right, modulo $n$. At width 19 the selected pattern returns up to a shift of twelve after 43 steps. It takes $43\cdot19=817$ steps to return to the original coordinates.

\begin{table}[htbp]\centering\small
\caption{Complete column subsystems. The relative period and shift refer to the selected longest cycle.}\label{tab:strip}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Width & States & Max.\ transient & Max.\ period & Relative period & Shift\\\midrule
5&32&1&10&2&4\\
11&2,048&12&77&7&6\\
12&4,096&12&132&11&1\\
15&32,768&18&270&18&2\\
19&524,288&32&817&43&12\\
20&1,048,576&58&50&5&2\\\bottomrule
\end{tabular}
\end{table}

These counts describe the column-constant sector. Alternating rows, for instance, give a period-two orbit outside it. We leave the classification of autonomous line rules, their basins and the full temporal spectrum to the second paper.
\section{Finite observations}\label{sec:evidence}
\subsection{How much of the expanding box is empty?}
For a single missing site let $W_t=|H_t|$, $R_t=[-t,t]\times[0,2t]$ and define, for $t>0$,
\[
 g_t=\frac{W_t}{t^2},\qquad
 \rho_t=\frac{W_t}{(2t+1)^2},\qquad
 g_t=(4+4/t+1/t^2)\rho_t .
\]
Only $\rho_t$ measures the fraction of holes in the box. The density of holes on the entire infinite plane is zero at every finite time. We represent $H_t$ by a finite Boolean array with a known origin and an occupied exterior. To update, we add an occupied margin of four cells, compute counts and destinations, then keep the region allowed by \eqref{eq:cone}. The margin supplies every input in the radius-two neighbourhood of every retained target. This gives the following exact counts with rounded ratios.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$t$ & $W_t$ & $g_t$ & $\rho_t$\\\midrule
64&11,442&2.793457&0.687579\\
128&45,591&2.782654&0.690260\\
256&181,793&2.773941&0.690784\\
512&725,284&2.766739&0.690336\\
768&1,630,557&2.764481&0.690221\\
1024&2,895,878&2.761724&0.689757\\\bottomrule
\end{tabular}
\end{center}
For example, the final ratio $2.761724$ describes growth per $t^2$, while the holes occupy about $69\%$ of the box. The data suggest quadratic growth. Theorem~\ref{thm:front} gives only a linear lower bound. If every $L\times L$ square inside $R_t$ contained a hole for a fixed $L$, a disjoint packing would yield $W_t\ge\lfloor(2t+1)/L\rfloor^2$. A complete scan of successive times disproves the choice $L=4$. The first fully occupied $4\times4$ square appears at time 499 with upper left corner $(-280,0)$. This concerns a fully occupied square inside a particular trajectory. The forbidden square in Section~\ref{sec:front} is empty and applies to every image.

\subsection{Finite domains and periodic backgrounds}
A deterministic torus with $M$ sites has $2^M$ states. Each orbit has a least transient $\mu$ and a least eventual period $p$, with $\mu+p\le 2^M$. Brent's cycle-finding algorithm \cite{Brent} computes both with $O(\mu+p)$ updates using a constant number of full configurations. We test equality of the configurations themselves. Exhausting a time or evaluation budget leaves the answer undetermined.

For a small exploratory sample we drew one initial configuration for each combination of side $8,16,32$ and occupancy probability $0.1,0.5,0.9$. All 2001 states from time zero through time 2000 were distinct within each run. At side 32, the ranges of occupied counts over times 1801--2000 were $268$--$308$, $263$--$303$ and $266$--$308$, respectively, out of 1024. These observations do not separate a long transient from a long cycle or establish a limiting density.

For a spatially and temporally periodic background we precompute the neighbour counts and incoming multiplicities in every phase of one tile, counting each birth as a contribution at its own site. A finite difference set affects sources only within distance one. For each affected source, subtract its original contribution and add its corrected contribution. A site enters the next difference set exactly when the corrected and original multiplicities disagree on whether they are positive. This comparison handles collisions.

The eleven tiles comprise $C_2$, $C_3$, the checkerboard, five column patterns and three row patterns. The column words are $\w{10}$, $\w{100}$, $\w{110}$, $\w{1100}$ and $\w{1110}$. The row words are $\w{10}$, $\w{100}$ and $\w{110}$. Flipping each position of each specified tile once gave 41 initial disturbances. A deletion in $C_2$ healed immediately. The other 40 runs crossed 2,000 differences within the 100-step budget. Their later behaviour is undetermined.
\section{Research programme and open problems}\label{sec:questions}
Several questions can be tested by changing a single entry of an experiment. The distinction between a table, a background and an observable is particularly useful here.

\subsection{How much of the sea changes?}
\paragraph{Growth from one vacancy.}
Is $W_t=\Theta(t^2)$ for rule 3240? Does the fraction $\rho_t$ tend to a limit? A positive lower limit would settle the first question. A weaker intermediate target is a lower bound on the number of rows containing a positive fraction of holes. Theorem~\ref{thm:front} provides one such row. The twelve classes of Corollary~\ref{cor:twelve} invite a controlled comparison. With their common upper edge held fixed, how different can their interior growth rates be?

\paragraph{Waves, ends and collisions.}
How long can the ends of a finite empty segment preserve the wave in its middle beyond the guaranteed time in Section~\ref{sec:strip}? Can two initially separate disturbances merge into a bounded travelling pattern on a periodic background? Compare a disturbed state with the undisturbed background at the \emph{same phase}. For the core in Theorem~\ref{thm:wave}, can the exponential settling bound be replaced by a linear one? At length 20 the maximum transient among all cores is 27, with 814 fixed cores.

\subsection{What can a snapshot tell us about its past?}
\paragraph{Inversion and repair.}
Given a target, can one decide whether it has a predecessor, count those predecessors, or reconstruct one efficiently? These questions change if only a window is observed or if a predecessor must lie on a specified torus. For rule 3240, which predecessors of $C_2$ have occupied sites outside $C_2$? Can a deletion pattern that fails \eqref{eq:repair} recover exactly after several ticks? The independent-set count gives a baseline for full preimage counts.

\paragraph{Orbits and loss of information.}
On each finite domain the functional graph consists of directed cycles with trees feeding into them. How do the longest transient, the period distribution and the largest basin grow with the domain? Two trajectories may meet at equal times, or enter the same cycle at different phases. One can also ask when they first agree up to translation. For a fixed torus, which cycles maximize the ratio of ordinary to relative period? Can one predict the eventual translation stabilizer from a small part of the transient?

\subsection{What survives a change of scale or geometry?}
\paragraph{Density and transport.}
For independent initial occupancy of probability $p$ on $\Z^2$, does the expected occupancy at the origin converge? More generally, which translation-invariant probability measures are stationary? On a torus, averaging \eqref{eq:mass} over a complete cycle balances effective births and merger losses. Do cycles with the same mean occupancy have different currents? A directly measurable current is the sum of the chosen displacement vectors before wrapping and merging, divided by area and elapsed time.

\paragraph{Algebra and prediction.}
On a finite domain write the Boolean coordinates of $F^t$ as multilinear polynomials over $\mathbb F_2$, imposing $x_i^2=x_i$. How fast do degree, support and the number of essential inputs grow? Can a statistic of this representation predict the appearance of a moving edge? For exact prediction, specify whether the output is one bit or the entire state and whether the time horizon is written in unary or binary. The latter can describe exponentially many ticks with a short input.

\paragraph{Comparing families.}
Which template pairs permit a lower-dimensional invariant system like that of Proposition~\ref{prop:stripclasses}? How does the answer change on triangular or hexagonal cells, or on parallel layers of cubes? Which relative cycles survive when a periodic seam is replaced by a wall? To separate a boundary effect from a bulk effect, start with the same patch and compare its evolution up to the first time the dependency region meets the seam.

\subhead{An experiment comparing twelve rules}
Consider classes 720 and 3240, with inverse words $\w{12876543}$ and $\w{21876543}$. Starting with a single vacancy at the origin, the two rules give identical configurations for the first three ticks, with 4, 13 and 26 holes. At tick four the totals are 47 and 45, yet both upper edges grow identically forever. How many distinct growth rates occur among the twelve tables in Corollary~\ref{cor:twelve}?

To obtain all twelve inverse words, take either $\w{12}$ or $\w{21}$ as a prefix, append $\w{8}$, any permutation of $\w{567}$ and finally $\w{43}$. Each resulting inverse word is already canonical. Their class numbers are
\[
 \begin{array}{c|rrrrrr}
 \text{Prefix}&\multicolumn{6}{c}{\text{Class numbers in increasing order}}\\
 \w{12}&666&672&690&696&714&720\\
 \w{21}&3186&3192&3210&3216&3234&3240
 \end{array}
\]
For a comparison through tick $t\ge1$, a centred vacancy on a square torus of side at least $4t+1$ suffices. The radius-two bound separates the possible effects of neighbouring periodic copies, so the number of holes per tile agrees with the infinite-plane count through that tick.

The edge recurrence also admits a finite local check. Place the target at $(-1,0)$ with all rows above row zero occupied. Only the two rows $0,1$ in columns $-2$ through $2$ can vary in its dependency square. We checked Lemma~\ref{lem:top} for each of the $2^{10}$ assignments to these cells and each of the twelve tables, comparing the arrival test in \eqref{eq:update} with the edge formula. The proof in Section~\ref{sec:front} explains why the check works.
\clearpage
\begingroup\small
\appendix
\section{Reproducibility}\label{sec:archive}
The public project is at \project. The interactive explorer uses a torus. Separate routines handle an infinite exterior. From the project root with Python 3.10 or later and NumPy installed, run
\begin{quote}\small\ttfamily
python -m unittest discover -s tests -v\\
python reproduce.py\\
python reproduce.py --full
\end{quote}
The last command writes fresh results and compares them to the supplied CSV and JSON files. The full run also verifies additional one-dimensional results reserved for the companion paper. Run without optimization so the assertions execute. The four lattice panels are regenerated by \texttt{python make\_figures.py}.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.38\linewidth}>{\raggedright\arraybackslash}p{.56\linewidth}@{}}
\toprule
Computation & Selected files under \texttt{papers/01/data/}\\\midrule
Seed merger, square witness and exact cycle & \texttt{plane.json}, \texttt{witnesses.json}\\
Minimum codes and spatial constraints & \texttt{structure.json}, \texttt{constraint\_graphs.json}, \texttt{symbolic\_counts.csv}\\
Deletions and background tests & \texttt{erasures.json}, \texttt{local\_checks.json}, \texttt{perturbations.json}\\
Cores and column cycles & \texttt{cores.json}, \texttt{strips.csv}, \texttt{strip\_cycles.json}\\
Single vacancy and sampled tori & \texttt{growth.csv}, \texttt{growth\_check.json}, \texttt{random\_tori.json}\\\bottomrule
\end{tabular}
\end{center}

The plane checks compare independent torus implementations and test all 511 nonempty hole sets in a $3\times3$ window. The deletion tests cover all 4,608 choices on the $6\times6$ and $6\times8$ tori. The sparse background algorithm agrees with large periodic arrays in 352 multi-step comparisons. For the finite segment of length 61, the central rows give 405 comparisons through time eight.

The spatial constraints were also checked on all 32,736 words of widths 5 through 14. Core graphs cover 2,097,150 states of lengths 1 through 20. The finite tail test makes 28,504 comparisons. For the comparison of classes 720 and 3240 use a $21\times21$ torus with a central vacancy. Four ticks lie within the time for which the expanding boxes of periodic copies are disjoint.

The torus sample uses NumPy's PCG64 with seed 20261111, iterating first over side length and then probability in increasing order. Each bitmap is reflected horizontally to express it in the canonical frame. The archived bitmaps determine the runs independently of the random generator.

\subhead{Rechecking the class counts}
The following check reproduces Propositions~\ref{prop:first} and~\ref{prop:stripclasses} using the catalogue. At one tick a $7\times7$ torus isolates the central vacancy from its periodic copies. The second test projects onto the coordinate perpendicular to the count-two direction.
{\footnotesize
\begin{verbatim}
from collections import Counter
import numpy as np
from sardines.catalogue import MOORE, forward, representative
from sardines.finite import step

a = np.ones((7, 7), dtype=bool)
a[3, 3] = False
holes, strips = Counter(), 0
for j in range(1, 5041):
    holes[int((~step(a, rank=j)).sum())] += 1
    p = [MOORE[i] for i in forward(representative("SQ8", j))]
    if 0 in p[1]:
        axis = p[1].index(0)
        strips += p[4][axis] * p[7][axis] == -1
assert holes == {4: 1440, 6: 1800, 7: 1440, 8: 360}
assert strips == 1080
\end{verbatim}
}
\endgroup

\end{document}